\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,booktabs}
\usepackage[margin=27mm,top=28mm,bottom=29mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,65,93}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Prime intervals and finitely presented groups in a single Noetherian domain of dimension five},pdfauthor={Riki Kase},pdfsubject={Noncommutative ring theory}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F^+}
\newcommand{\op}{\mathrm{op}}
\newcommand{\m}{\mathfrak m}
\newcommand{\n}{\mathfrak n}
\newcommand{\ordiso}{\simeq_{\rm ord}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\pht}{ht}
\DeclareMathOperator{\Kdim}{Kdim}
\DeclareMathOperator{\gldim}{gl.dim}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\ann}{ann}
\DeclareMathOperator{\Sym}{Sym}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\textit{Prime intervals and finitely presented groups}\hfil Riki Kase\quad\thepage}%
\let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\maketitle}{\thispagestyle{plain}\begingroup\centering
{\LARGE\bfseries\@title\par}\vspace{10pt}{\large\@author\par}\vspace{9pt}\endgroup}
\makeatother
\title{Prime intervals and finitely presented groups\\in a single Noetherian domain of dimension five}
\author{Riki Kase\\[2pt]\small\href{https://orcid.org/0009-0004-1394-7620}{ORCID 0009-0004-1394-7620}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a countable noncommutative domain $R$, Noetherian on
both sides, with a unique maximal two-sided ideal $P$. For every
finite nonempty pure two-dimensional simplicial complex, its nonempty
face poset is isomorphic to the entire open interval $(Q,P)$ for some
principal two-sided prime $Q$ of height one. Thus every finitely
presented group occurs as the fundamental group of the order complex
of an open prime interval in this one ring. All primes are completely prime and primitive
on both sides, and saturated chains with common endpoints have equal
lengths. The height of $P$, both module Krull dimensions and both
global dimensions are five. This height is sharp. In any ring, if the order complex of an
open prime interval above a height-one prime has a component
with nonfree fundamental group, the upper endpoint has height at least five. For the fixed pair $R,P$, simple connectivity is undecidable
when the lower endpoint is specified by a list of triangles.
We also compute the module Krull and global dimensions of tensor
powers of two subalgebras of the first Weyl algebra. In either family,
for any subgroup permuting the factors, the invariant ring has a
unique maximal two-sided ideal $p$. The order complex of $(q,p)$
is simply connected for every prime $q$ with $\operatorname{ht}p-\operatorname{ht}q\ge 4$.
\end{abstract}


\section{Introduction}

Which finite complexes can be recovered from the primes of a
single Noetherian domain? Fix a maximal two-sided ideal $P$ and
allow only the height-one prime $Q$ below it to vary. Between $Q$
and $P$, take every prime as a vertex, every comparable pair as
an edge, and every chain of three primes as a filled triangle.
Can these spaces include a sphere, a torus and a real projective
plane in the same ring?

All rings have an identity. We order the two-sided prime ideals of $R$
by inclusion and write $\Delta D$ for the simplicial complex of
nonempty finite chains of a poset $D$. Write $\Delta(Q,P)$ for
$\Delta((Q,P))$. A prime is completely prime if its factor ring
is a domain. Chain lengths count strict inclusions. A principal
two-sided ideal $RaR$ consists of finite sums of elements $ras$.

\paragraph{Intervals and embeddings.}
A finite closed prime interval in a commutative Noetherian ring
cannot contain a chain of three distinct points. Indeed, quotienting
by the lower prime and localizing at the upper one would give a
local domain of dimension at least two with finite spectrum. Every
nonzero nonunit would lie in a height-one prime by the principal
ideal theorem, contradicting finite prime avoidance. In fact, a finite poset is the spectrum of a commutative Noetherian
ring exactly when it has no three-element chain \cite[Theorem~1.1]{Li}.

In contrast, Heitmann \cite[Theorem~2.1]{Heitmann} embedded every
finite poset into the spectrum of a commutative Noetherian domain
preserving cover relations. Colbert and Loepp
\cite[Theorem~6.7]{CL} achieved this with a Noetherian UFD.
Preserving covers permits additional primes between the images of
nonadjacent elements. Such points can change the topology. For instance,
the six nonempty proper subsets of a three-element set form a circle
after passage to the order complex. Adjoining the full set fills the
circle by six triangles.

For noncommutative rings the construction of Abrams, Aranda Pino,
Mesyan and Smith \cite[Definition~15, Lemma~17 and Theorem~18]{AAMS} realizes every finite poset as
the prime spectrum of a Leavitt path algebra. Their construction
adjoins points for certain downward directed subsets without least
elements. In a finite poset every nonempty downward directed subset
has a least element, so no such points arise. We impose both
Noetherian conditions and the domain condition, and realize all the
prescribed face posets as entire intervals in one spectrum.

\begin{thm}\label{main}
There is a countable noncommutative domain $R$ over $\Q$, Noetherian
on both sides, with a prime ideal $P$ satisfying the following properties.
\begin{enumerate}
\item Every proper two-sided ideal is contained in $P$. We have
$R/P\simeq\Q$, $P^2=P$ and $R\simeq R^{\op}$.
\item For every finite nonempty pure two-dimensional simplicial complex
$K$ there is an $a_K\in R$ such that $Q_K=Ra_KR$ is prime of height one and
\[
 (Q_K,P)\ordiso\F(K),
 \qquad |\Delta(Q_K,P)|\cong |K|.
\]
Here $\F(K)$ is the inclusion poset of all nonempty faces, and the
second map is a homeomorphism.
\item Every prime is completely prime and both left and right primitive.
Each closed prime interval admits a saturated chain, and all such chains
with the same endpoints have the same length.
\item The height of $P$ and the two dimensions on each side all equal five.
\[
 \pht P,\quad\Kdim({}_RR),\quad\Kdim(R_R),\quad
 \operatorname{l.gl.dim}R,\quad\operatorname{r.gl.dim}R .
\]
\end{enumerate}
\end{thm}

We use Gabriel--Rentschler dimension for the regular modules. Purity
means that every maximal face has three vertices. No connectedness is
required in Theorem~\ref{main}.

\begin{cor}\label{groups}
For this fixed pair $R,P$ and every finitely presented group $\Gamma$,
some $Q_K$ as above has $|\Delta(Q_K,P)|$ path connected and
$\pi_1(|\Delta(Q_K,P)|,b)\simeq\Gamma$ for every base point $b$.
\end{cor}

The underlying topological realization is classical. A finite group
presentation gives a finite two-dimensional CW complex with the
prescribed fundamental group \cite[Corollary~1.28 and its proof]{Hatcher}.
The Adian--Rabin theorem on triviality of finitely presented groups
\cite{Adian,Rabin} then gives undecidability of simple connectivity
for presentation complexes. Our contribution here is to realize these
groups, and this decision problem, inside the prime spectrum of a
single ring with a fixed upper endpoint. Section~\ref{topology} gives
an effective construction by triangles that ensures purity.
The height bound is sharp for nonfree fundamental groups. Below height
five the relevant order complexes are graphs, while the real
projective plane gives a group of order two at height five.

\paragraph{The comparison.}
A comparison helps isolate the role of the face poset. Tsutsui
\cite[Theorems~6.2 and 6.4]{T} describes the ideals of tensor powers
and of their symmetric-group invariants under hypotheses on a single
augmented algebra. The prime posets in these two cases are a Boolean
lattice and a chain, respectively. What happens for intermediate
permutation groups?

\newpage
\begin{thm}[Comparison]\label{compare}
Let $k=\Q$, $W=k\langle x,\partial\mid\partial x-x\partial=1\rangle$,
and put
\[
 A=k+xW,\qquad C=k\langle x,x\partial,x\partial^2\rangle\subset W .
\]
Use the augmentation of $A$ with kernel $xW$ and its restriction to
$C$. For a finite set $E$ of cardinality $n$ and $B\in\{A,C\}$ put
$T_B=B^{\otimes E}$ over $k$.
\begin{enumerate}
\item Both tensor powers are left and right Noetherian domains.
The dimensions on either side, before taking invariants, are
\[
\begin{array}{ccc}
\toprule
 &\text{module Krull dimension}&\text{global dimension}\\
\midrule
 T_A&n&n\\
 T_C&n&2n\\
\bottomrule
\end{array}
\]
\item For $G\le\Sym(E)$ let $S=T_B^G$. Write $\pi_K$ for augmentation
outside $K\subseteq E$ and $q_K=\ker(\pi_K|_S)$. These are all the primes
of $S$, they are completely prime, and
\[
 q_K\subseteq q_L\quad\Longleftrightarrow\quad
 gL\subseteq K\text{ for some }g\in G.
\]
Thus the prime poset is dual to the subset orbit poset.
We have $\pht q_K=n-|K|$, and $p=q_\varnothing$ is the unique
maximal two-sided ideal.
\item If $|K|\ge4$, then $|\Delta(q_K,p)|$ is simply connected and
$(q_K,p)$ has at most $2^{|K|}-2$ points. In particular this applies to
every height-one lower endpoint for $n\ge5$, with at most fourteen
points when $n=5$.
\end{enumerate}
\end{thm}

There is no assumption that $G$ preserves $K$. For the trivial group
and $|K|=3$ the circle above shows that the uniform bound four is sharp.

\begin{cor}\label{contrast}
$A^{\otimes5}$ satisfies parts (1), (3) and (4) of Theorem~\ref{main}.
Its five height-one primes are principal as two-sided ideals. For each,
the open interval up to the maximal ideal has order complex the
barycentric subdivision of the boundary of a tetrahedron.
\end{cor}

The comparison separates two features of Theorem~\ref{main}.
The five dimensions and the sphere already occur together in
$A^{\otimes5}$. Yet in either five-factor family, even after taking
permutation invariants, no interval of the indicated kind has
fundamental group $\Z/2$.

Tsutsui's primitive extension theorem \cite[Theorem~2.8]{TP} preserves
the two-sided ideal lattice and ideal products of a left and right
Noetherian $\Q$-domain, and therefore preserves its prime intervals.
In \cite[Corollary~2.10]{TP} he applies it to the descending-chain
example of \cite{Chain}.

\paragraph{Construction.}
The starting point here is a different example, the block localization
and skew polynomial idealizer of \cite{Kase}, where the exceptional
maximal ideal has infinite height. The use of idealizers of right
ideals $I$ in Noetherian domains $T$ with $T/I$ non-Artinian as a
right $T$-module goes back at least to Stafford \cite{Stafford}.
Section~\ref{idealizer} verifies this feature directly for $I=(X-1)T$.

We arrange the facets within each block to form a cone. The primes
strictly above the vertex of the cone and strictly below the maximal
ideal then record precisely the faces of its link. A moving orbit of
maximal ideals in the coefficient ring supplies a faithful simple
module. Inverting the skew variable gives left--right symmetry.
Using cones with four-element facets bounds the heights independently
of the number of faces or the fundamental group of the link.

Sections~\ref{coeff}--\ref{global} establish the ring-theoretic assertions.
Section~\ref{topology} recovers the links and proves the group-theoretic
consequences. Section~\ref{comparison} proves the comparison results.

\section{Cones and the coefficient ring}\label{coeff}

Identify each finite nonempty family $K\subseteq\binom{\N}{3}$ with
the complex it generates. Choose a computable injection $e$ from such
families to $\N$, for instance by recursively encoding sorted lists
using $0$ for the empty list and $1+\langle a,b\rangle$ for a head
$a$ and a coded tail $b$. Use the pairing function
$\langle a,b\rangle=b^2+a$ if $a<b$ and $a^2+a+b$ otherwise. Set
\[
 b_K=\max\bigcup K,\qquad v_K=2^{\langle e(K),b_K+2\rangle},
 \qquad j_K(i)=v_K+1+i.
\]
Let $\D$ consist of the sets
$D_{K,s}=\{v_K\}\cup j_K(s)$ for $s\in K$ and all their subsets,
including the empty face. Since $v_K\ge 2^{b_K+2}>b_K+1$, the block
for $K$ lies in $[v_K,2v_K)$. Distinct blocks start at distinct powers
of two and are disjoint. Thus each positive integer belongs to only
finitely many facets, and every facet has size four.

Let $p_i$ be the $i$th odd prime, $i\ge1$, and set
\[
 \mathcal B=k[t,y_i:i\ge1],\qquad \m_D=(y_i:i\in D),\qquad
 \n_j=(t-2^j)\quad(j\in\Z),
\]
where $D$ runs over the facets and $k=\Q$. Let $\Sigma$ be the complement of the union
of these primes and put $H=\Sigma^{-1}\mathcal B$. The automorphism
$\sigma(t)=2t$, $\sigma(y_i)=p_i y_i$ fixes each $\m_D$ and takes
$\n_j$ to $\n_{j-1}$. It extends to $H$.

\begin{lem}\label{H}
$H$ is a countable Noetherian domain with maximal ideals precisely
$\m_DH$ and $\n_jH$. Both its Krull dimension and its global dimension
are four.
\end{lem}
\begin{proof}
The listed primes of $\mathcal B$ are pairwise incomparable. Every nonzero
polynomial belongs to only finitely many of them, by local finiteness
for the coordinate primes and the root bound in $t$ for the others.

Suppose a nonzero ideal $L$ disjoint from $\Sigma$ is contained in none of
the listed primes. Fix $0\ne f\in L$. For each listed $\mathfrak a$
containing $f$, choose $g_{\mathfrak a}\in L\setminus\mathfrak a$.
Choose distinct variables $z_{\mathfrak a}$ among the $y_i$ absent
from $f$ and all the $g_{\mathfrak a}$ and outside every facet whose
prime contains $f$. Reduce
\[
 f+\sum_{\mathfrak a\ni f}z_{\mathfrak a}g_{\mathfrak a}
\]
modulo any listed prime. If $f$ survives, the constant coefficient in
the surviving new variables is nonzero. Otherwise the corresponding
linear coefficient survives. The surviving variables remain algebraically
independent over the other variables, so the displayed element belongs
to $L\cap \Sigma$. This proves the assertion on maximal ideals.

At each maximal ideal the local ring is a polynomial ring in four or
one variables over the rational function field in the remaining
variables, localized at the origin, using $t-2^j$ in the second case.
For a nonzero ideal of $H$ choose a nonzero element $a$ in it. At the
finitely many maximal ideals containing $a$ choose finite local
generating sets from the ideal. Together with $a$ these generate
globally, since the quotient vanishes locally everywhere. Thus $H$ is
Noetherian of dimension four. The regular local criterion and the
local test for global dimension \cite[Tags 00O9 and 00OC]{Stacks} give the other equality.
Countability follows from the construction.
\end{proof}

\section{The skew Laurent ring and the Noetherian conditions}\label{idealizer}
Put
\[
 T=H[X,X^{-1};\sigma],\qquad Xh=\sigma(h)X,\qquad
 w=X-1,\quad P=wT,\quad R=k+P .
\]
The skew Hilbert basis theorem and localization at $X$ give both
Noetherian conditions for $T$. The highest and lowest exponents of
nonzero Laurent polynomials add under multiplication. Thus $T$ is a
domain, and multiplication by $w$ increases their difference, called
the width, by one. In particular $R=k\oplus P$, $P$ is a two-sided
ideal of $R$, and $R/P=k$. The ring $R$ is countable and
$[w,wt]=wtX\ne0$.

\begin{lem}\label{fixed}
For a Noetherian right $T$-module $M$, the space
$Z(M)=\{v\in M:vX=v\}$ is finite dimensional over $k$.
\end{lem}
\begin{proof}
If this space is nonzero choose a nonzero fixed vector $v$ with
$\ann_H(v)$ maximal among such annihilators. We have
$vhX^i=v\sigma^{-i}(h)$, so $vT=vH$. For $u\in Z(M)\cap vT$ write
$us=vf$ with $s\in \Sigma$, $f\in \mathcal B$. For a monomial $b=t^a\prod y_i^{e_i}$,
the vectors $ub,vb$, when nonzero, have eigenvalue
$(2^a\prod p_i^{e_i})^{-1}$ for right multiplication by $X$.
Unique factorization separates these eigenvalues. Comparing components
gives $(s_bu-f_bv)b=0$, where the subscripts denote coefficients.
Since $vs\ne0$, some $b$ has $s_b\ne0$ and $vb\ne0$.
The fixed vector $s_bu-f_bv\in vH$ is annihilated by
$\ann_H(v)+(b)$, strictly larger than $\ann_H(v)$. Hence it vanishes.

Thus $Z(M)\cap vT=kv$. Repeat in $M/vT$. The inverse images of the
successive submodules form a strictly ascending chain until the fixed
space is zero. At each step the map on fixed spaces has one-dimensional
kernel. The chain terminates by Noetherianity.
\end{proof}

As in the idealizer constructions of Stafford \cite{Stafford}, the
right $T$-module $T/P$ is not Artinian. The map $h\mapsto h+P$ identifies
$H$ with $T/P$ as a right $H$-module. It is injective by width and
surjective since $1+P$ is fixed by $X$ and generates $T/P$ over $T$.
Under this identification right multiplication by $X$ acts as
$\sigma^{-1}$, so right $T$-submodules correspond to $\sigma$-stable
ideals of $H$. For any vertex $i$, the element $y_i$ is a nonzero
nonunit. Hence $H\supsetneq y_iH\supsetneq y_i^2H\supsetneq\cdots$ gives
a strictly descending chain of right $T$-submodules.

Since $H$ is a domain, every nonzero element of $T/P$ has zero
$H$-annihilator. Taking $v=1+P$ in the proof of Lemma~\ref{fixed}
therefore gives $Z(T/P)=k(1+P)$. Now $aP\subseteq P$ is equivalent
to $aw\in P$, or $a+P\in Z(T/P)$. Hence
\[
 R=\{a\in T:aP\subseteq P\}.
\]

For an ascending chain $V_i$ of right ideals of $R$, the right ideals
$V_iP=V_iwT$ of $T$ eventually stabilize at $L$. Then $L\subseteq V_i$
and $V_i/L\subseteq Z(T/L)$. Lemma~\ref{fixed} gives stabilization.
The anti-automorphism of $T$ fixing $H$ and sending $X$ to $X^{-1}$
takes $R$ to $k+Tw$. The map $c+wa\mapsto c+aw$ is an isomorphism
from $R$ onto the same ring. This proves $R\simeq R^{\op}$ and the
left Noetherian condition.

\section{Classification of the primes}\label{spec}
Since $t$ avoids all the listed primes, it is a unit of $H$. We have
$tX^it^{-1}=2^{-i}X^i$. Interpolation
on the finite support of each element of a two-sided ideal $J$ of $T$
therefore separates its homogeneous components. Consequently
$J=(J\cap H)T$ and $J\cap H$ is $\sigma$-stable. Clearing denominators
and interpolating under $\sigma$ separates monomials in $\mathcal B$. Since $t$
is a unit, $J$ is generated by monomials in the $y_i$.

For $F\in\D$ put $I_F=(y_i:i\in F)H$ and $J_F=I_FT$.
A facet containing $F$ shows that the image of $\Sigma$ modulo the indicated
variables avoids zero. Thus $H/I_F$ and $T/J_F$ are domains, and all
variables outside $F$ survive. Conversely the indices of variables in
a proper ideal of $T$ form a face. Indeed, for every finite nonface
$U$, the sum $\sum_{i\in U}y_i$ belongs to $\Sigma$. In particular at most
four variables can belong to the ideal. Each $y_i$ is normal in $T$,
so a prime containing a monomial contains a variable dividing it.
The primes of $T$ are exactly the $J_F$, ordered by inclusion of faces.

The identity $t^{-1}wt-2w=1$ gives $TwT=T$ and $P^2=P$.
Products of additive subgroups below include finite sums.

\begin{lem}\label{transfer}
If $I$ is a proper two-sided ideal of $R$ and $J=TIT$, then
$PIP=wJ=I$.
\end{lem}
\begin{proof}
Set $L=TIwT\subseteq J$. If $L\ne T$, then
$T/L=(H/(L\cap H))[X^{\pm1};\bar\sigma]$. Right multiplication by
$w$ is injective here, since the new highest coefficient is the old
highest coefficient. Thus $iw\in L$ gives $i\in L$ for all $i\in I$,
so $L=J$. This also holds if $L=T$. Hence $wJ=PIP\subseteq I$.

If $J=T$, then $P\subseteq I$ gives $I=P$. Otherwise in $T/J$ the
two extreme coefficients of $wa$ for $a\ne0$ are $-a_l$ and
$\bar\sigma(a_m)$, where $l,m$ are the lowest and highest exponents
of $a$. Hence $wa$ cannot be constant. It follows that
$R\cap J=wJ$, proving the reverse inclusion. Neither cancellation
argument requires a domain as coefficient ring.
\end{proof}

For every two-sided ideal $J$ of $T$, $wJ$ is an ideal of $R$ contained
in $P$. Using $TwT=T$ gives
\[
 T(wJ)T=J,\qquad (wJ)(wJ')=wJJ'.
\]
Thus $P$ contains every proper two-sided ideal. If $wJ$ is prime and
$J\ne T$, the product identity implies that $J$ is prime. Conversely
$R/wJ_F$ embeds into $T/J_F$. We have proved
\begin{equation}\label{class}
 \Spec R=\{C_F=wJ_F:F\in\D\}\sqcup\{P\},\qquad
 C_F\subseteq C_{F'}\ \Longleftrightarrow\ F\subseteq F'.
\end{equation}
All these primes are completely prime. As $T(wy_i)T=Ty_iT$,
Lemma~\ref{transfer} gives $C_{\{i\}}=R(wy_i)R$ for each vertex $i$.

\begin{prop}\label{chains}
$\pht C_F=|F|$ and $\pht P=5$. Every closed prime interval
has a saturated chain, and each such chain has length the difference
of the endpoint heights.
\end{prop}
\begin{proof}
Between faces the interval is Boolean on the difference. Each face
extends to a facet by adding one vertex at a time, and precisely the
four-element facets are covered by $P$. The empty face gives zero.
\end{proof}

\section{Primitivity on both sides}
The quotient by $P$ is a field. For a nonempty face $F$ put
$b=\prod_{i\notin F,\ F\cup\{i\}\in\D}y_i$. This is a finite product,
possibly $1$. Then $wb$ lies in every prime strictly above $C_F$ and
outside $C_F$. In $T/J_F$ the polynomial
$1-wb=1+b-\sigma(b)X$ has width one, since the surviving monomial
$b$ satisfies $1+b\ne0$. Thus it is a nonunit even in $T/J_F$.
The image of $wb$ in $R/C_F$ lies outside the Jacobson radical.
On either side the radical is the intersection of the primitive ideals.
Since these are prime, zero in the quotient must be primitive on both sides.

To treat zero, extend the proper right ideal $\n_0HT$ to a maximal right
ideal $N$ of $T$. Then $N\cap H=\n_0H$. No monomial in the $y_i$
vanishes at $t=1$, so by Section~\ref{spec} no nonzero two-sided ideal
is contained in $N$. Hence $U=T/N$ is a faithful simple right $T$-module.

Set $V=\{u\in U:uP=0\}$. This is a proper right $R$-submodule.
If $u\notin V$, then $uP$ is a nonzero right $T$-submodule, hence
equals $U$. Thus $U/V$ is simple over $R$. If $a\in R$ annihilates
it, then $UaP=0$, so $aP=0$ and $aw=0$. This forces $a=0$.
The anti-isomorphism gives left primitivity as well.

\section{Module Krull dimension}\label{kr}
We recall the finite bounds on deviation. A poset has deviation at most
$-1$ if it contains no strictly comparable pair. For $d\ge0$, deviation
at most $d$ means that in every descending sequence $L_0\ge L_1\ge\cdots$,
the closed intervals $[L_{i+1},L_i]$ eventually have deviation at most
$d-1$. At $d=0$ this is the descending chain condition. Module Krull
dimension is the deviation of the submodule lattice.

\begin{lem}\label{dev}
Let $f:\mathcal L\to \mathcal M$ be monotone with descending chain condition on each
fiber. Any finite nonnegative bound on the deviation of $\mathcal M$ holds for
$\mathcal L$ as well. Finite products of posets of deviation at most $d$ have
deviation at most $d$.
\end{lem}
\begin{proof}
For bound zero the images stabilize and the fiber condition applies.
For a positive bound restrict the map to each successive interval and
use induction with the corresponding interval between the images as
target. For products apply the same induction componentwise, since
intervals are products of intervals.
\end{proof}

\begin{lem}\label{comm}
The ideal lattice of a commutative Noetherian ring $\Lambda$ of finite
dimension $d$ has deviation at most $d$.
\end{lem}
\begin{proof}
For $0\le n\le d$ we prove that $[I,\Lambda]$ has deviation at most $n$
whenever all primes containing $I$ have height at least $d-n$. Proceed
in increasing order of $n$, taking a maximal counterexample $I$ for
each fixed $n$ if one exists. Clearly $I\ne \Lambda$.

If $I$ is not prime take $a,b\notin I$ with $ab\in I$. The monotone map
\[
 L\longmapsto (L+(a),(L:a))\in [I+(a),\Lambda]\times[(I:a),\Lambda]
\]
has no strictly comparable pair in any fiber. Indeed if $L\subseteq L'$
have equal images, write $x\in L'$ as $y+ca$ with $y\in L$.
Then $c\in(L':a)=(L:a)$. Both lower bounds in the product strictly
contain $I$, so Lemma~\ref{dev} contradicts maximality.

If $I$ is prime a descending chain reaching $I$ stabilizes. Otherwise
every prime above any term has height at least $d-n+1$. For $n=0$
every term must be $\Lambda$. For $n>0$ the preceding induction step bounds
every successive interval by $n-1$. This again contradicts the choice
of $I$. Take $n=d$ and $I=0$.
\end{proof}

\begin{lem}\label{sequence}
If $\mathcal L$ satisfies the ascending chain condition and has deviation at
most $d\ge0$, its nondecreasing sequences ordered termwise have
deviation at most $d+1$.
\end{lem}
\begin{proof}
In a descending chain of sequences consider their eventual values.
Far enough along the chain each interval $J$ between successive
eventual values has deviation at most $d-1$. For such a pair choose
$m$ after which both sequences are constant. Their interval embeds
in the product of $\mathcal L^m$ and the poset of nondecreasing sequences in
$J$, by separating prefix and tail. For $d=0$ the latter poset is a
singleton, and for $d>0$ its deviation is at most $d$ by induction.
Apply Lemma~\ref{dev}.
\end{proof}

Send a right ideal $I$ of $R$ to the right ideal $IP$ of $T$.
In a descending chain in one fiber over $L$ with first term $I_0$,
the module $I_0/L$ is finitely generated and killed by $P$, hence
finite dimensional over $k$. Thus any nonnegative deviation bound
for right ideals of $T$ applies to those of $R$.

Contract a right ideal of $T$ to $H[X;\sigma]$. Let $A_n$ consist of
the left coefficients of $X^n$ in elements of the contraction of degree
at most $n$. Right multiplication by $h\in H$ multiplies this coefficient
by $\sigma^n(h)$, so $A_n$ is an ideal of $H$. Right multiplication by
$X$ gives $A_n\subseteq A_{n+1}$. Comparable right ideals with the
same sequence coincide. Subtracting an element of the smaller
contraction with matching leading coefficient and inducting on degree
gives equal contractions. Negative exponents can be cleared on the
right. Lemmas~\ref{dev}--\ref{sequence} now give the upper bound $4+1$.

For the lower bound, if $\Lambda$ is a domain and $0\ne b\in J$ for a
proper two-sided ideal $J$, then
\[
 b^i\Lambda/b^{i+1}\Lambda \simeq \Lambda/b\Lambda \twoheadrightarrow \Lambda/J
\]
as right modules. The corresponding intervals in the descending
chain of principal right ideals contain copies of the submodule lattice
of $\Lambda/J$. Thus a chain of completely prime ideals of length $s$ forces
module Krull dimension at least $s$ whenever this dimension exists.
Apply Proposition~\ref{chains} and pass to the opposite ring for the
left side.

\section{Global dimension}\label{global}
\subsection{An upper bound for the Laurent ring}
For the next two subsections put $\Lambda=T^{\op}$. Thus $Xh=\sigma^{-1}(h)X$ in $\Lambda$.
For a left $\Lambda$-module $M$ set $V=\Hom_H({}_H\Lambda,{}_HM)$ with action
$(af)(b)=f(ba)$. There is an exact sequence
\[
 0\longrightarrow M\xrightarrow{\eta}V\xrightarrow{\delta}V\longrightarrow0,
 \qquad \eta(m)(b)=bm,\quad (\delta f)(b)=X^{-1}f(Xb)-f(b).
\]
The skew relation gives $H$-linearity in $b$ and $\delta$ commutes
with the indicated $\Lambda$-action. Evaluation at $1$ splits $\eta$ over
$H$. In the kernel of $\delta$ one has $f(X^j)=X^jf(1)$ for every
integer $j$. To solve $\delta f=g$, set $f(1)=0$ and use
$f(X^{j+1})=X(g(X^j)+f(X^j))$ in both directions on the left $H$-basis.

Coinduction preserves injectives by exactness of restriction and is
itself exact by freeness. By Lemma~\ref{H}, $V$ has injective dimension
at most four. Thus every $M$ has injective dimension at most five,
giving $\gldim \Lambda \le5$ on the left.

\subsection{Nonvanishing in degree five}
Fix a facet $D=\{i_1,\dots,i_4\}$ and let
$F_j=\{i_1,\dots,i_j\}$, $U_j=\Lambda/J_{F_j}^{\op}$ and $N=U_4$.
Write $\rho_b$ for right multiplication by $b$.
For $0\le j<4$ set $y=y_{i_{j+1}}$. Normality and regularity in
$U_j$ give short exact sequences of left $\Lambda$-modules
\begin{equation}\label{shift}
 0\longrightarrow U_j\xrightarrow{\rho_y}U_j
 \longrightarrow U_{j+1}\longrightarrow0.
\end{equation}
In particular $\pd_\Lambda U_j\le j$. Put $E_j=\Ext^j_\Lambda (U_j,N)$ and denote
the map induced contravariantly by $\rho_b$ by $b^*$. Starting with
$c_0=1$, put $c_{j+1}=c_j/p_{i_{j+1}}$ and $r_j=(c_jX-1)^{\op}$,
where the expression in parentheses is in $T$. We claim
\[
 y_i^*=0\ (i\in D),\qquad r_j^*:E_j\to E_j
 \text{ is not surjective}.
\]
For $E_0=N$ the maps are left multiplications, and $X-1$ has no
one-sided inverse by width in $T/J_D$.

Inductively the connecting map $\delta_j:E_j\to E_{j+1}$ for
\eqref{shift} is an isomorphism since $y^*=0$ and
$\Ext^{j+1}_\Lambda (U_j,N)=0$. For $ay=yb$ in $\Lambda$, the three right
multiplications by $a,b,b$ give a map of \eqref{shift} to itself.
Naturality gives $\delta_j a^*=b^*\delta_j$. Apply this first to
$a=b=y_i$ and then to $a=r_j,b=r_{j+1}$. The latter equality reads
$y(c_jX-1)=(c_{j+1}X-1)y$ in $T$. This proves both assertions.

Finally $\rho_{r_4}$ on $U_4$ is injective since $U_4$ is a domain
and $r_4\ne0$ in $U_4$. For its cokernel $L$, exactness
gives
\[
 0\ne\operatorname{coker}(r_4^*:E_4\to E_4)
 \hookrightarrow \Ext_\Lambda^5(L,N).
\]
Hence the right global dimension of $T$ is five.

\subsection{Restriction to the idealizer}\label{restrict}
Write $1=\sum a_ip_i'$ with $a_i\in T$, $p_i'\in P$, using $TP=T$.
The maps $t\mapsto p_i't$ take values in $R$ and give a finite
dual basis with the $a_i$. Thus $T_R$ is projective,
$P_R\simeq T_R$ and $\pd_R(R/P)\le1$.

Every $R$-linear map $f$ between right $T$-modules is $T$-linear. Indeed,
$f(upb)=f(u)pb=f(up)b$ for $p\in P,b\in T$, and $UP=U$ for every
right $T$-module $U$. Restricting a projective $T$-resolution preserves
projectivity and computes the same Ext groups between $T$-modules.
This proves the lower bound for $R$.

For a right $R$-module $M$, the right $T$-module $\Hom_R(T,M)$ has
action $(f\cdot t)(x)=f(tx)$. Evaluation at $1$ has kernel and cokernel
killed by $P$. Indeed $f(px)=f(1)px$ for $p\in P$, and $mp$ is the
value at $1$ of $x\mapsto m(px)$. The kernel and cokernel are direct
sums of $R/P$, hence have projective dimension at most one. The source
has projective dimension at most five after restriction. Splitting the
sequence at the image yields $\pd_R M\le5$. The anti-isomorphism gives
the left equality.

\section{Topology and the decision problem}\label{topology}
\subsection{Recovering the whole interval}
Take $a_K=wy_{v_K}$. By \eqref{class}, $Q_K=C_{\{v_K\}}$ is generated
by $a_K$ as a two-sided ideal and has height one. The map
\[
 s\longmapsto C_{\{v_K\}\cup j_K(s)}\qquad(s\in\F(K))
\]
preserves and reflects order. If $Q_K<C_F<P$, then $v_K\in F$.
Every facet containing $F$ lies in the block for $K$, hence is
$D_{K,t}$ for some $t\in K$. Removing $v_K$ and subtracting $v_K+1$
from every remaining label recovers a unique nonempty face $s\subseteq t$.
This proves surjectivity.

The order complex is the barycentric subdivision of $K$. Explicitly,
a point with masses $\lambda_s$ on a chain of faces maps to the point
with coordinates $x_i=\sum_{s\ni i}\lambda_s/|s|$. Its support is the
largest face of positive mass. The least positive coordinate times the
size of the support recovers the mass of this face. Subtract its uniform
contribution and repeat on the remaining support. This inverts the
continuous map, which is a homeomorphism by compactness.
This completes the proof of Theorem~\ref{main}.

For example, the boundary of a tetrahedron gives four primes of height
two, six of height three and four of height four. The table counts
chains of one, two and three points, including all comparable pairs.
\begin{center}
\begin{tabular}{lccc}
\toprule
$K$ & primes at heights $2,3,4$ & chains & $\pi_1$\\
\midrule
One triangle & $(3,3,1)$ & $(7,12,6)$ & $1$\\
Tetrahedron boundary & $(4,6,4)$ & $(14,36,24)$ & $1$\\
Torus & $(9,27,18)$ & $(54,162,108)$ & $\Z^2$\\
Real projective plane & $(6,15,10)$ & $(31,90,60)$ & $\Z/2$\\
\bottomrule
\end{tabular}
\end{center}
For the torus use a periodic $3$ by $3$ grid with the same diagonal
in every square. For the projective plane take triangles
$123,124,135,146,156,236,245,256,345,346$. Every vertex link is a
pentagon, and this connected closed surface has Euler characteristic one.

\subsection{From a presentation to triangles}\label{triangles}
\begin{proof}[Proof of Corollary~\ref{groups}]
We make the passage from presentation complexes to pure simplicial complexes explicit. This also gives the algorithm required for Corollary~\ref{decision}. First convert
the presentation to one with a finite nonempty set of symbols $\mathcal X$ and
a set $\mathcal R\subseteq \mathcal X^3$ of relations
\[
 \Gamma=\langle a_x\ (x\in \mathcal X)\mid a_xa_y=a_z\ ((x,y,z)\in \mathcal R)\rangle .
\]
Use the empty word $e$, all positive one-letter words and all suffixes
of relators as symbols. Impose $a_e^2=a_e$. For suffixes $it$ and
$i^{-1}t$ impose $a_i a_t=a_{it}$ and $a_i a_{i^{-1}t}=a_t$,
respectively. Impose $a_r a_e=a_e$ for each relator $r$.
Induction on length determines all symbols from the original generators
and shows that the required relations are exactly the original ones.
Only equality of strings is tested.

Take distinct vertices $O,U$ and $L_x,D_x,V_x,W_x$ for $x\in \mathcal X$.
Take the following triangles and all their faces.
\begin{center}
\begin{tabular}{ll}
\toprule
Index & Triangles\\
\midrule
$x\in \mathcal X$ & $OUL_x,\ OV_xD_x,\ UL_xD_x,\ UV_xD_x,\ UD_xW_x$\\
$(x,y)\in \mathcal X^2$ & $OD_xW_y,\ OV_xL_y,\ L_xD_xW_y$\\
$(x,y,z)\in \mathcal R$ & $V_xL_yW_z,\ UV_xW_z$\\
\bottomrule
\end{tabular}
\end{center}
The edges from $O$ form a spanning tree. In the edge presentation of
the fundamental group we kill these edges, multiply in path order and use
$[ij][jk]=[ik]$ on each triangle. Put $g_x=[UD_x]$. Triangles through
$O$ give $[UL_x]=[V_xD_x]=[D_xW_y]=[V_xL_y]=1$. The other triangles
in the first two rows give
\[
 [L_xD_x]=[UV_x]=[UW_x]=[L_xW_y]=g_x.
\]
The last row gives $[V_xW_z]=g_y$ and $g_xg_y=g_z$. Thus
$a_x\mapsto g_x$ defines a surjection. Conversely assign the indicated
values with $a_x$ replacing $g_x$, assigning $a_x^{-1}a_z$ to
$[V_xW_z]$. This works even if several $y$ occur for the same $(x,z)$.
All triangle relations hold and the loop $OUD_xO$ maps to $a_x$.
The maps are inverse. Apply Theorem~\ref{main} to this connected pure
complex and use change of base point.
\end{proof}

\subsection{Sharpness and undecidability}
\begin{prop}\label{sharp}
Let $Q<P'$ be primes in any ring, with $\pht Q=1$ and
$\pht P'\le4$. Equip $|\Delta(Q,P')|$ with the weak topology of
its closed simplices. Each connected component has free fundamental
group, even when $(Q,P')$ is infinite.
\end{prop}
\begin{proof}
Three strictly increasing interior points, together with a prime
strictly below $Q$ and the endpoints, would give a chain of length
five. Thus the complex is a graph. Each component has free fundamental
group by the maximal-tree theorem for graphs \cite[Propositions~1A.1 and 1A.2]{Hatcher}.
\end{proof}

In particular $\Z/2$ forces height at least five, attained for the
real projective plane in Theorem~\ref{main}. When all primes are
completely prime, Section~\ref{kr} gives the same lower bound for both
module Krull dimensions. We make no minimality assertion for global
dimension.

\begin{cor}\label{decision}
For the fixed $R,P$ of Theorem~\ref{main}, take as input a finite
list of triples of natural numbers. Interpret the triples as sets and
discard repetitions to form $K$. Promise that $K$ is nonempty, every
triple has three distinct entries, and $|K|$ is path connected.
No algorithm halting on all promised inputs decides whether
$|\Delta(Q_K,P)|$ is simply connected.
\end{cor}
\begin{proof}
We use a concrete version of the Adian--Rabin obstruction
\cite{Adian,Rabin}. Kegel, Li and Ren \cite[Theorem~1.3]{KLR} give a
computably enumerable family of
four-generator eleven-relator presentations with undecidable triviality
problem. A decision procedure for the promised inputs would decide
triviality on this family. Indeed, apply Section~\ref{triangles} to each presentation. Encode each
vertex by pairing its type with its word code. The three rows can be
enumerated by finite loops over symbols, ordered pairs and relations.
Every output satisfies the promise, and the order complex is simply
connected precisely when the presented group is trivial.
\end{proof}

This input specifies the lower endpoint by its triangles. It requires
no test for primality of arbitrary ring elements. Even an algorithm
taking the finite inclusion table of the interval would decide the
same problem, since that table is computable from the nonempty faces.

\section{Tensor powers and permutation invariants}\label{comparison}
Return to the notation of Theorem~\ref{compare}. All tensor products
are over $k$. We first classify the primes independently of the
dimension calculations.

\subsection{A single factor}
\begin{lem}\label{factor}
For $B=A,C$ the augmentation ideal $I$ is the unique nonzero proper
two-sided ideal and $\End_{B\text{-}B}(I)=k$.
\end{lem}
\begin{proof}
For $C$ this is \cite[Lemma~8.1]{T}. Its ideal generated by
$h=x\partial$ contains $x$ and $x\partial^2$ by the commutator relations,
so is the indicated kernel.

For the Blair--Tsutsui example $A$ \cite{BT}, see also \cite[p.~19]{T},
we give the details. Here $I=xW$ and for $0\ne a\in A$,
$IaI=xW(ax)W=xW$ by simplicity of $W$ and $ax\ne0$. Also $A/I=k$.
Since $WI=W$, write $1=\sum s_jp_j$ with $s_j\in W,p_j\in I$.
A right $A$-linear map $f:W\to W$ satisfies
$f(w)=\sum f(s_j)p_jw$ because $p_jw\in I$, so is left multiplication.
Under $W_A\simeq I_A$ via $w\mapsto xw$, the left action is by $k+Wx$.
The centralizer of $x$ is $k[x]$ by comparison of differential orders.
Commuting also with $\partial x$ forces a polynomial to be constant.
\end{proof}

\subsection{The orbit poset}
The embedding $T_B\hookrightarrow W^{\otimes E}$ gives a domain.
Use $B=k\oplus I$ to write $V_J$ for the tensor space with $I$ in
positions $J\subseteq E$ and $k1$ elsewhere. Set $[J]\le[K]$ if
$gJ\subseteq K$ for some $g\in G$. Composition gives transitivity and
cardinality gives antisymmetry. We have
\[
 T_B=\bigoplus_J V_J,\qquad V_JV_L\subseteq V_{J\cup L},\qquad
 S=\bigoplus_{[J]}U_{[J]},\qquad
 U_{[J]}=\Big(\bigoplus_{J'\in[J]}V_{J'}\Big)^G.
\]
Then $F_{[J]}=\bigoplus_{[L]\ge[J]}U_{[L]}$ is a two-sided ideal of $S$.
Each $U_{[J]}$ is nonzero by summing the distinct translates of the
tensor with $x$ in positions $J$ and $1$ elsewhere. The projection
$\pi_K$ retains the components supported in $K$. Since an invariant on
an orbit is determined by any one component,
\begin{equation}\label{q}
 q_K=\bigoplus_{[J]\not\le[K]}U_{[J]} .
\end{equation}
This gives the asserted inclusion test, and the projection target is
a domain. To prove exhaustiveness we adapt \cite[Lemmas~6.1 and 6.5]{T}.

\begin{lem}\label{corner}
For nonempty $K$, let $G_K$ be the image in $\Sym(K)$ of the setwise
stabilizer of $K$. Write $D_K=B^{\otimes K}$ and $M_K=I^{\otimes K}$.
Then $M_K^{G_K}$ is a nonzero simple $D_K^{G_K}$-bimodule, and
$\pi_K(F_{[K]})=M_K^{G_K}\subseteq\pi_K(S)\subseteq D_K^{G_K}$.
\end{lem}
\begin{proof}
By Lemma~\ref{factor} and \cite[Lemma~6.1]{T}, $M_K$ is a simple
$D_K$-bimodule. In the skew group ring $D_K\rtimes G_K$ the ideal
$M_K\rtimes G_K$ is the direct sum of the simple $D_K$-bimodules $M_Kg$.
For distinct $g,h$ choose $i$ with $g(i)\ne h(i)$ and let
$u=x^{\otimes K}$. An isomorphism carrying $ug$ to $zh$ would give
\[
 x_{g(i)}z=zx_{h(i)},\qquad z\ne0,
\]
since $x_{g(i)}ug=ugx_i$. Separate the $g(i)$th position and write
$z=\sum a_r\otimes b_r$ with minimal length. Linear independence of the $b_r$
implies that the span of the $a_r$ is stable under left multiplication
by $x$. This contradicts transcendence of $x$ and the domain property.

Every ideal of $D_K\rtimes G_K$ inside $M_K\rtimes G_K$ is therefore a sum
of a subset of these pairwise nonisomorphic summands. Right translation
permutes them transitively. Thus $M_K\rtimes G_K$ is simple as a bimodule.
Since $k=\Q$, the order of $G_K$ is invertible in $k$. For the
averaging idempotent $e=|G_K|^{-1}\sum_{g\in G_K}g$ we have
$e(D_K\rtimes G_K)e\simeq D_K^{G_K}$ and $e(M_K\rtimes G_K)e\simeq M_K^{G_K}$ via
$de\leftrightarrow d$ for invariant $d$. The latter contains $ue\ne0$.
Any nonzero subbimodule of this corner generates $M_K\rtimes G_K$ as an
ideal. Multiplying on both sides by $e$ recovers the subbimodule,
proving simplicity.

Only the $K$-component of $F_{[K]}$ survives projection. Conversely
translate an element of $M_K^{G_K}$ placed in this component once to each
orbit position and sum. Stabilizer invariance makes the result
well defined. The last inclusion follows by equivariance for the
stabilizer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{compare}(2)]
Given a prime $q$, choose $K$ of maximum size with
$F_{[K]}\not\subseteq q$, possible since $F_{[\varnothing]}=S$.
If $[J]\not\le[K]$, every support in $F_{[J]}F_{[K]}$ has size
greater than $|K|$. Hence the product lies in $q$ and primeness gives
$F_{[J]}\subseteq q$. By \eqref{q}, $q_K\subseteq q$.

For $K=\varnothing$ the quotient is $k$. Otherwise strict inclusion
would give $0\ne z\in\pi_K(q)$. Since $D_K^{G_K}$ is a domain,
$M_K^{G_K}zM_K^{G_K}$ is a nonzero ideal of $D_K^{G_K}$ inside $M_K^{G_K}$. By
Lemma~\ref{corner} it equals $M_K^{G_K}$ and lies in $\pi_K(q)$.
Together with $q_K\subseteq q$ this implies $F_{[K]}\subseteq q$,
a contradiction. The argument needs no surjectivity onto $D_K^{G_K}$.

Strict comparisons change cardinality, and a gap of at least two
allows an intermediate subset between comparable representatives.
Thus every saturated chain from $q_E=0$ to $q_K$ has length $n-|K|$.
The greatest prime $q_\varnothing$ is the unique maximal two-sided
ideal since every maximal two-sided ideal is prime.
\end{proof}

\subsection{Simple connectivity of orbit intervals}
\begin{lem}\label{orbit}
For any permutation group on a finite set $E$ and $K\subseteq E$
with $|K|\ge4$, the order complex of $([\varnothing],[K])$ in the
subset orbit poset is simply connected.
\end{lem}
\begin{proof}
Call cardinality the rank, and call the orbits of individual elements
colors. Every orbit in the interval has a representative in $K$.
Rank one consists of the colors present in $K$. The colors below a
rank-two point are exactly those of the two members of any representative.

Every point joins a color, and any two distinct colors join through a
pair, so the complex is connected. The same argument shows that the
nonempty strict lower interval of any point $[F]$ of rank at least
three is connected, using representatives in $F$. In a closed edge
path remove repetitions and take a vertex of highest rank. If this
rank is at least three, both neighbors lie in its strict lower interval.
Join them there by an edge path. This replacement preserves the
homotopy class of the loop, since adjoining $[F]$ to that interval
gives a cone. Repeating in decreasing order of rank leaves ranks one
and two.

A two-edge return to one color is a backtrack. Between distinct colors
$\alpha,\beta$ all two-edge paths are homotopic relative to their
endpoints. Indeed, represent the two intermediate points by pairs
$\{a,b\},\{a',b'\}\subset K$ with $a,a'$ of color $\alpha$ and
$b,b'$ of color $\beta$. Insert the pair $\{a,b'\}$ between them.
Two consecutive pairs either coincide or have union of size three.
The orbit of this union is still inside the interval, and its lower
cone contains both paths.

Choose one representative in $K$ of each color present. A circuit
through three different colors can now be made to use the three pairs
of their representatives. It contracts in the lower cone on their
triple. Hence two successive moves through three distinct colors
shorten to one, and a return can be made a backtrack. Every closed
edge path contracts. The edge-path description of the fundamental
group finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{compare}(3)]
Order reversal preserves the collection of chains. Apply part (2) and
Lemma~\ref{orbit}. The nonempty proper subsets of $K$ map onto the
open interval by $J\mapsto q_J$. For a height-one prime, $|K|=n-1$.
\end{proof}

For five factors the full symmetric group gives just one point at
each interior height, hence a filled triangle. The trivial group gives
a subdivided sphere. Their second homology groups differ, although
all intermediate groups give trivial fundamental group.

\subsection{Dimensions for the idealizer}
\begin{proof}[Proof of Theorem~\ref{compare}(1) for $A$]
The empty tensor product is $k$. The anti-automorphism $\tau$ of $W$
given by $\tau(x)=x,\ \tau(\partial)=-\partial$ induces the
anti-automorphism $c+xw\mapsto c+x\tau(w)$ of $A$.

For mixed products of $n$ factors $A,W$ we show Noetherianity, the
upper bound $n$ for module Krull dimension and equality $n$ for global
dimension. Induct on $n$ and, for fixed $n$, on the number of $A$
factors. For $W^{\otimes n}$ these are the classical characteristic-zero
Weyl algebra dimension theorems. For module Krull dimension see
\cite[Theorem~6.6.15]{MR}, and for global dimension see \cite{Roos}. For $n\ge1$ let $D$ be a
mixed product of $n-1$ factors and put
\[
 S_0=D\otimes W,\qquad R_0=D\otimes A,\qquad B_0=D\otimes xW=xS_0.
\]
Here $x,\partial$ are in the last factor. For a right ideal $N$ of
$R_0$, both $Y=NB_0$ and $L=NS_0$ are right ideals of $S_0$, with
$Y\subseteq N\subseteq L$. Put $M=N/Y$, a right $D$-module. There is
a right $S_0$-module isomorphism
\begin{equation}\label{layers}
 M\otimes_k(W/xW)\longrightarrow L/Y,\qquad
 (a+Y)\otimes(w+xW)\longmapsto aw+Y .
\end{equation}
It is well defined since $NxW\subseteq Y$, and surjective since $D$
commutes with the last factor. Use the basis $1,\partial,\partial^2,\ldots$
of $W/xW$. In a relation $\sum_{j=0}^r m_j\partial^j=0$ in $L/Y$,
right multiplication by $x^r$ gives $r!m_r=0$ because $m_jx=0$.
Descending induction proves injectivity. Likewise the kernel of right
multiplication by $x$ on $L/Y$ is exactly $N/Y$. Thus
\[
 N=\{a\in L:ax\in Y\}.
\]
Consequently $N\mapsto(Y,L)$ embeds the right ideal poset of $R_0$
into the square of that of $S_0$. The ascending chain condition and the
deviation bound follow by induction and Lemma~\ref{dev}. For the pure
power $A^{\otimes n}$, part (2) with trivial group gives a completely
prime chain of length $n$, hence the matching lower bound by
Section~\ref{kr}.

For global dimension, $S_0B_0=S_0$ gives $1=\sum s_jp_j$ with $p_j\in B_0$.
As $p_jS_0\subseteq R_0$, the map $s\mapsto(p_js)_j$ is a split embedding
of right $R_0$-modules into a finite free module. Also each $R_0$-linear
map between right $S_0$-modules is $S_0$-linear by
$f(ms)=\sum f(ms_j)p_js=f(m)s$. As in Section~\ref{restrict},
restriction preserves Ext between such modules. Thus the right global
dimension of $R_0$ is at least that of $S_0$, namely $n$.

Under \eqref{layers} the submodule $N/Y$ corresponds to
$M\otimes_k(A/xW)$, so $L/N\simeq M\otimes_k(W/A)$ over $R_0$.
We have $\pd_D M\le n-1$. The sequence
$0\to A\to W\to W/A\to0$ is a projective resolution on the right
by the same splitting with $D=k$. Tensoring the two resolutions over
$k$ gives $\pd_{R_0}(L/N)\le n$. Since $L$ is a right ideal of $S_0$,
$\pd_{S_0} L\le n-1$, a bound preserved under restriction. The sequence
$0\to N\to L\to L/N\to0$ gives $\pd_{R_0}N\le n-1$. Thus all cyclic
right modules have projective dimension at most $n$, which suffices
by Baer's criterion applied to the $n$th cosyzygy of any right module.
The anti-automorphisms give the left assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{contrast}]
The prime poset is Boolean by Theorem~\ref{compare}(2). Its prime
quotients are $A^{\otimes m}$, where $m$ counts the surviving factors.
Each height-one prime is generated by $x$ in the deleted position
since $AxA=I$. The sum of all these primes is idempotent as $I^2=I$,
and has quotient $k$. Countability and noncommutativity follow from
the Weyl realization and $[x\partial,x]=x$.

For $m>0$ let $A^{\otimes m}$ act on
$(x_1\cdots x_m)k[x_1,\ldots,x_m]$. Interpolation in the commuting
operators $x_i\partial_i$ extracts a monomial from any nonzero vector.
Multiplication by $x_i$ raises its exponent, and $x_i\partial_i^2$
lowers any exponent at least two by one. Thus the module is simple.
A nonzero kernel would meet $I^{\otimes m}$ nontrivially since the ring
is a domain. It would then contain this whole simple bimodule by
\cite[Lemma~6.1]{T}, yet $x_1\cdots x_m$ acts nontrivially. For
$m=0$ the ring is a field. The anti-automorphism gives right
primitivity. Finally the four remaining positions yield the nonempty
proper subsets of a four-element set in reverse order. Complementation
gives the desired face poset. The dimensions follow from
Theorem~\ref{compare}.
\end{proof}

\subsection{Dimensions for the three-generator algebra}
\begin{proof}[Proof of Theorem~\ref{compare}(1) for $C$]
Assume $n\ge1$. As in the proof of \cite[Theorem~7.1]{T}, the tensor
product filtration has commutative affine associated graded ring by
\cite[Eq.~(4)]{T}, giving both Noetherian conditions. We distinguish
the module and global dimensions below from the Gelfand--Kirillov
dimension of the symmetric invariants in \cite[Theorem~8.2]{T}.

Write $u=x,h=x\partial,v=x\partial^2$. The relations
\[
 [h,u]=u,\quad [h,v]=-v,\quad uv=h(h-1),\quad vu=h(h+1)
\]
and the normal form \cite[Eq.~(3)]{T} identify $C$ with the generalized
Weyl algebra over $k[h]$ with shift $h\mapsto h-1$ and parameter
$a=h(h+1)$. Extend scalars to the uncountable algebraically closed
field $\mathbb C$. Every maximal ideal of the base has infinite orbit,
and at most two translates of $a$ vanish at a given point.
Bavula and Lenagan \cite[Theorems~1.4 and 2.2]{BL} give module Krull
dimension one for a single factor and $n$ for the tensor power.
Extension of scalars embeds the ideal lattices on either side by
faithful flatness, so the upper bound descends. The completely prime
chain of length $n$ from part (2) gives the lower bound. Interchanging
$u,v$ and fixing $h$ gives an anti-automorphism.

Since $a$ has no repeated root, Liu \cite[Theorem~1.1]{Liu} gives
Hochschild cohomological dimension two. This is the projective dimension
of the diagonal module $C$ over $C\otimes_k C^{\op}$. Tensoring $n$
copies of a length-two bimodule projective resolution over $k$ gives
one of length $2n$ for $C^{\otimes n}$. It is split exact after
augmentation and restriction to either side, since the regular module
is free. Tensoring on that side with an arbitrary module gives a
projective resolution on the other side. Indeed a free bimodule gives
a free one-sided module after this operation, since $k$ is a field.

For the lower bound use the presentation
\[
 C=U/(\Omega),\qquad U=U(\mathfrak{sl}_2(k)),\qquad
 \Omega=H^2+2H+4FE .
\]
The standard generators $E,F,H$ map to $u,-v,2h$ respectively.
The Lie relations and $\Omega=0$ are equivalent to the four relations
above. Let $J$ be the augmentation ideal of $U$. Since the Lie algebra
is perfect, $J=J^2$. Write $\Omega=\sum a_i b_i$ with $a_i,b_i\in J$.
For $\bar J=J/(\Omega)$ the two augmentation sequences identify
\[
 \Tor_2^C(k,k)\simeq
 \ker(\bar J\otimes_C\bar J\xrightarrow{\rm mult}\bar J).
\]
The class $\sum\bar a_i\otimes\bar b_i$ in this kernel is nonzero.
Indeed lifting the factors and multiplying defines a balanced map
to $J/\Omega J$ by centrality of $\Omega$. The class maps to
$\Omega\bmod\Omega J$, nonzero since $U$ is a domain by PBW,
$\Omega\ne0$ and $1\notin J$. The K\"unneth formula over $k$ gives
$\Tor_{2n}^{C^{\otimes n}}(k,k)\ne0$. This proves both lower bounds.
\end{proof}

\section{Scope of the formalization}\label{formal}
We used Lean 4.36.0 and Mathlib revision
\href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{\texttt{fc4f59e577fe}}.
The \href{https://github.com/metalica-program/NoetherianRings/tree/857d6fcfa2c071c0c47156fc27e4ccd0b439800b/PrimeIntervals}{Lean sources and verification instructions}
are available at commit \texttt{857d6fcfa2} of
\texttt{metalica-program/NoetherianRings}. Three manifests record
source hashes and kernel replays.
The main declarations depend only on \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{The fixed pair.}
For one fixed pair, \texttt{OneRow.paper} gives Theorem~\ref{main},
Corollary~\ref{groups}, the finite case of Proposition~\ref{sharp}
and undecidability for total procedures.
For the promise version (\texttt{OneRow.Decision.noPartialAlgorithm}),
the inputs are lists of triples of natural numbers.
We ported the four-generator family of Kegel, Li and Ren \cite{KLR}
to this toolchain, retaining the copyright and MIT license notices.

Primes are proper two-sided ideals satisfying the sandwich criterion.
Complete primeness is separate. Module Krull dimensions use deviation
of the left ideal lattices of the ring and its opposite. Global dimension
bounds cover all modules in the base universe. Lean classifies primes
by localization from a skew polynomial ring. The full ideal
correspondence in Lemma~\ref{transfer} is a separate argument in the text.

\paragraph{Arbitrary intervals.}
For Proposition~\ref{sharp}, \texttt{InfiniteIntervals.lean} uses the
final topology for the inclusions of finite chain simplices.
For finite posets, \texttt{WeakOrder.finiteHomeo} recovers the coordinate
model. The proof contracts vertex stars and their nonempty pairwise
intersections. Since no three distinct stars meet, edge labels embed
the fundamental group into a free group. Nielsen--Schreier gives
freeness. Component inclusions induce isomorphisms on fundamental groups.

\paragraph{The comparison.}
Lean proves Theorem~\ref{compare}(1) including the empty product,
deriving the Weyl algebra bounds directly. For $C$ it uses two
embeddings into $W$ related by the automorphism interchanging $u,v$
and negating $h$. A degree-two cocycle and second syzygies give the
global dimension lower bound. The proofs via \cite{BL,Liu} above
are independent.

\texttt{TensorOriginal.lean} and \texttt{CFixed.lean} give the orbit
descriptions and simple connectivity (\texttt{SimplyConnectedSpace}).
\texttt{FixedMaximum.lean} and \texttt{FixedCount.lean} cover maximality,
heights and sizes. The polynomial-module proof of primitivity in
Corollary~\ref{contrast} is an additional argument in the text.

\paragraph{Methodology and use of AI.}
The author directed the investigation and used OpenAI's ChatGPT and
Codex extensively to develop constructions and proofs, search the
literature, test finite instances, write and check Lean proofs, and
draft and revise the English text. Anthropic's Claude assisted with
editorial review. The author reviewed the abstract and the meaning of the main results,
but has not checked the individual proofs or the Lean code. The author
takes responsibility for the paper. Lean checks the encoded
statements and does not establish priority.

\subsection*{Guide to the proof files}
Check \texttt{InfiniteIntervals} (which imports \texttt{Sharpness})
and \texttt{ComparisonResults}. Names below are relative to \texttt{OneRow}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Selected declarations\\
\midrule
Theorem~\ref{main} & \texttt{certificate}, \texttt{paper}\\
Corollary~\ref{groups} & \texttt{universalIntervals}\\
Proposition~\ref{sharp} & \texttt{componentFreeCW}, \texttt{primeIntervalFreeCW}\\
Height bound and attainment & \texttt{twoNeedsFiveCW}, \texttt{heightSharp}\\
Corollary~\ref{decision} & \texttt{Decision.noPartialAlgorithm}\\
Theorem~\ref{compare}(1) & \texttt{ComparisonResults.idealizer}\\
 & \texttt{ComparisonResults.threeGenerators}\\
Theorem~\ref{compare}(2) & \texttt{Concrete.originalSpec}, \texttt{CaseC.fixedSpectrum}\\
Orbit intervals in Theorem~\ref{compare}(3) & \texttt{Concrete.originalInterval}, \texttt{CaseC.fixedInterval}\\
Five-factor bound & \texttt{Concrete.sizeAtFive}, \texttt{CaseC.sizeAtFive}\\
\bottomrule
\end{tabular}
\end{center}
The auxiliary finite check enumerates the $156$ subgroups of
$\Sym(5)$ and tests $365$ pairs consisting of a subgroup and an orbit
of four-element subsets. These counts include conjugate subgroups.
The proof of Lemma~\ref{orbit} is independent of this computation.

\end{document}